\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Periodic variance transfer and regularity in QuickXsort},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{Periodic variance transfer and regularity\\in QuickXsort}
\author{Christopher D. Long}
\date{8 December 2026}
\begin{document}
\maketitle

\begin{abstract}
QuickXsort partitions its input, sorts one side by an external method
and recurses on the other. We study fixed odd median samples with
independent subcosts given the split. Conditioning first proves the
quadratic bound conjectured by Edelkamp, Weiß and Wild for the
nonrecursive variance term. If the linear coefficient of the external
mean oscillates with the binary logarithm of the size, the increase
in the phase-averaged quadratic variance coefficient is comparable to
the squared $L^2$ norm of that oscillation, uniformly in the buffer
ratio. At half buffer the hybrid mean determines the external mean
profile, with a loss of one Sobolev derivative in inversion.
For top-down and queue merging the hybrid mean profile has a Lipschitz
first derivative but is never twice continuously differentiable.
We give corrected queue mean bounds for the AofA 2026 analysis and
verify its four hybrid variance enclosures independently.
\end{abstract}

\section{Which fluctuations survive the split?}
A periodic term of small amplitude in the mean comparison count of
Mergesort has two different effects in QuickMergesort. Averaging over
the random split smooths the term in the mean. The same split turns
variation in that term into an additional source of variance. We
quantify both effects. Throughout, a phase average means integration
over one period of the binary logarithm with respect to uniform
measure. Our variance comparison does not impose an ordering at each
input size.

Edelkamp and Wei\ss{} introduced the QuickXsort scheme~\cite{Quick}.
Wild~\cite[Theorem~1 and Sec.~9.3]{Wild} studied fixed-sample mean
transfer and anticipated smoothing by random subproblem sizes.
For fixed samples, Edelkamp, Wei\ss{} and Wild~\cite[Theorem~4.10,
Remark~4.11 and Sec.~9.6]{EWW} made their variance transfer conditional
on cancellation in a second-moment calculation. They also pointed out
the effect of periodic means and the apparent smoothing in
QuickMergesort~\cite[Sec.~5.2]{EWW}. We first resolve the cancellation
question for their distributional recurrence. A direct argument transfers
continuous periodic mean and variance profiles.

Ischebeck, Lesny and Neininger (ILN)~\cite[Theorems~6--7]{ILN} give
phase-indexed distributional limits, a mean multiplier and a Fourier
variance formula for half-buffer QuickMergesort. In those special cases
the sum of squares below is already implicit in their equations
(17)--(18) at frequency zero, with the proper external profile.
We prove a uniform two-sided estimate for that sum, a stable inverse for
the mean at half buffer and an exact regularity result at every buffer
ratio. We also examine the external queue input and the smoothness
statement in the published conference version. A separate
paper~\cite{Long} treats growing samples. None of its limit theorems
is needed here.

\section{Conditional variance and periodic transfer}\label{sec:transfer}
Write $\lg=\log_2$, $b=\ln 2$ and $\mathbb T=\R/\Z$. We count key
comparisons on distinct keys. Above a fixed cutoff admitting the sample,
take the median of a fresh uniform subset of $2h-1$ keys, $h\ge1$ a
fixed integer. Remove the pivot. Sort the larger side by the external
method X if the smaller side has at least $\alpha$ times its size, and
sort the smaller side by X otherwise. Recurse on the remaining side.
The fixed parameter $\alpha\in[0,1]$ specifies a split rule. The
algorithm must separately provide any workspace required by X.

Let $R$ and $S=n-1-R$ be the recursive and external sizes.
Conditionally on these sizes the subcosts have their ordinary
size-dependent laws on uniform permutations with fresh randomness and
are independent. In distribution we use
\begin{equation}\label{eq:rec}
 C_n=d_n+C'_R+X'_S,\qquad d_n=n+O(1)
\end{equation}
with deterministic partition and selection cost $d_n$, bounded base
costs and zero cost at size zero. The primes refer to the conditional
copies. This is the model of~\cite[eq.~(23)]{EWW}, with one child
selected for each role. A particular implementation using the other
side as a buffer requires justification of the conditional laws.
For a comparison model one may independently shuffle each input before
its call, shuffling the recursive side after X finishes using it as a
buffer, provided X uses buffer keys only for storage.

Set $r=\alpha/(1+\alpha)$. Then $(R/n,S/n)$ converges in law to
$(Z,W)$ with $W=1-Z$ and
\begin{equation}\label{eq:density}
 f_Z(z)=p(z)\mathbf1_{(r,1/2)\cup(1-r,1)}(z),\qquad
 p(z)=\frac{2z^{h-1}(1-z)^{h-1}}{\mathrm B(h,h)} .
\end{equation}
Indeed rounding independent uniforms to ranks and redrawing on
collisions gives a uniform sample without replacement, with redraw
probability $O(1/n)$. The median of the uniforms has the beta law
with parameters $(h,h)$. Fold it at $1/2$ and use the larger fraction
for recursion when the smaller is below $r$. The switches have zero
limiting probability. This includes $r=0$ and $r=1/2$.

Use $c,x$ for the means of $C,X$ and $v,v_X$ for their variances.
By total variance,
\begin{equation}\label{eq:tv}
 v(n)=\E v(R)+t_v(n),\qquad
 t_v(n)=\E v_X(S)+\Var\bigl(c(R)+x(S)\bigr).
\end{equation}
This is the nonrecursive term of~\cite[eq.~(24)]{EWW} when symmetry
is used with half weight for each role at a tie. Either deterministic
assignment at equal sizes gives the same $R,S$. The half weight matters
when replacing two symmetric expectations by twice one of them.

\begin{proposition}\label{prop:bound}
If $x(n)=an\lg n+O(n)$ and $v_X(n)=O(n^2)$, then $t_v(n)=O(n^2)$.
\end{proposition}
\begin{proof}
Put $0\lg0=0$ and $H_2(z)=-z\lg z-(1-z)\lg(1-z)$. The identity
\[
 R\lg R+S\lg S=(n-1)\lg(n-1)-(n-1)H_2(R/(n-1))
\]
shows that $c(n)-an\lg n$ satisfies a one-child mean recurrence with
toll $O(n)$ since $0\le H_2\le1$. Induction gives $c(n)=an\lg n+O(n)$
because $\E[R/n]\to\E Z<1$. Now subtract the constant
$a(n-1)\lg(n-1)$ inside the variance in~\eqref{eq:tv}.
The remainder is uniformly $O(n)$ by the same identity.
\end{proof}

Assume henceforth that $P,V$ are continuous real functions on $\mathbb T$,
$V\ge0$, and
\begin{equation}\label{eq:external}
 x(n)=an\lg n+nP(\lg n)+o(n),\qquad
 v_X(n)=n^2V(\lg n)+o(n^2).
\end{equation}
Write $g(z)=1-aH_2(z)$.

\begin{theorem}\label{th:transfer}
There are continuous $M,L$ on $\mathbb T$ such that
\[
 c(n)=an\lg n+nM(\lg n)+o(n),\qquad
 v(n)=n^2L(\lg n)+o(n^2).
\]
They are the unique continuous solutions of
\begin{equation}\label{eq:moments}
\begin{aligned}
 F_t&=g(Z)+W P(t+\lg W)+Z M(t+\lg Z),\\
 M(t)&=\E F_t,\\
 L(t)&=\E[Z^2 L(t+\lg Z)+W^2 V(t+\lg W)]+\Var F_t .
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Solve for $M$ and then for $L$ by contraction in the supremum norm,
with factors $\E Z$ and $\E Z^2$. For continuous $A$ on $\mathbb T$
the function $y^j A(t+\lg y)$ for $j>0$ extends continuously by zero
at $y=0$. Expectations of such terms and products at the finite fractions
therefore converge uniformly in $t$ to the limiting expectations by
compactness and a finite net in $t$. Also any sequence $o(m^j)$ divided
by $n^j$ is uniformly negligible over $m\le n$, by separating finitely
many small sizes.

Insert the proposed mean into~\eqref{eq:rec}, subtract $an\lg n$
and divide by $n$. The logarithmic terms and toll give
$g(R/(n-1))+o(1)$ uniformly by the entropy identity. The preceding
continuity argument gives absolute normalized error
$e_n=|c(n)-an\lg n-nM(\lg n)|/n$ satisfying
\[
 e_n\le \E[(R/n)e_R]+o(1),\qquad e_0=0 .
\]
Induction bounds $e_n$, and separating bounded $R$ gives
$\limsup e_n\le(\E Z)\limsup e_n$, hence $e_n\to0$.
Using this mean estimate in~\eqref{eq:tv}, the same argument for
first and second moments gives
\[
 t_v(n)/n^2=\E[W^2 V(t+\lg W)]+\Var F_t+o(1),
 \qquad t=\lg n .
\]
The variance error now obeys the preceding inequality with $(R/n)^2$
in place of $R/n$. This proves the claim.
\end{proof}

For odd $n$ and $j=(n-1)/2$, a tie has probability
$\binom{j}{h-1}^2/\binom n{2h-1}=O_h(n^{-1})$.
The estimates just proved bound all child second moments by
$O(n^2\lg^2 n)$. Hence even an asymmetric tie assignment in the
doubled expectations of~\cite[eq.~(24)]{EWW} changes their contribution
by at most $O_h(n\lg^2 n)=o(n^2)$.

\begin{remark}
The leading profiles also hold for an additional bounded random
selection charge, even if dependent on the subcosts, provided the
conditional subcall laws are retained. Indeed the normalized mean error
changes locally by $O(1/n)$. The entropy identity and the triangle
inequality give
$\norm{C_n-an\lg n}_2\le(\E u_R^2)^{1/2}+O(n)$, where
$u_m=\norm{C_m-am\lg m}_2$. Thus $u_n=O(n)$ by induction using
$\E[(R/n)^2]\to\E Z^2<1$. Cauchy--Schwarz bounds the extra local
variance and covariance terms by $O(n)$ in total.
\end{remark}

Write $\bar A=\int_0^1 A(t)\,dt$ for a phase average and put
\begin{equation}\label{eq:baseline}
 q=\frac{\E g(Z)}{\E W},\qquad
 L_*=\frac{\Var(g(Z)+q Z)+\bar V\,\E W^2}{1-\E Z^2}.
\end{equation}
In general $L_*$ depends on $a$. Table~3 of~\cite{EWW} uses $a=1$.
For constant profiles, $M=P+q$ and $L=L_*$. In particular
$t_v(n)/n^2\to(1-\E Z^2)L_*>0$ when $a>0$, since $g(z)+qz$
is strictly convex on a support interval. This proves also the positive
quadratic equivalent anticipated in~\cite[Sec.~9.6.4]{EWW} under its
constant-coefficient hypotheses.

\section{A strict increase in phase-averaged variance}\label{sec:gap}
For $k\in\Z$ use Fourier coefficients
$\widehat P_k=\int_0^1P(t)e^{-2\pi ikt}\,dt$ and set
\[
 u_k=2\pi ik,\qquad s_k=1+u_k/b,\qquad
 m_k=\frac{\E W^{s_k}}{1-\E Z^{s_k}} .
\]
Taking Fourier coefficients in~\eqref{eq:moments} gives
\begin{equation}\label{eq:mult}
 \widehat M_k=q\mathbf1_{\{k=0\}}+m_k\widehat P_k,\qquad m_0=1 .
\end{equation}
In the half-buffer merge case this is ILN~\cite[eq.~(16)]{ILN}.

\begin{theorem}\label{th:gap}
For each fixed $h$ there exists $c_h>0$, independent of $\alpha$, such that
\begin{equation}\label{eq:gap}
 c_h\norm{P-\bar P}_2^2\le
 \bar L-L_*=\sum_{k\ne0}D_k|\widehat P_k|^2
 \le\norm{P-\bar P}_2^2 ,
\end{equation}
where the norm is on $\mathbb T$ and
\[
 D_k=\frac{\E|W^{s_k}+m_k Z^{s_k}-m_k|^2}{1-\E Z^2}.
\]
Thus equality $\bar L=L_*$ characterizes a constant external mean profile.
\end{theorem}
\begin{proof}
Integrate the variance equation over a period. Translation preserves
the phase averages of both shifted profiles. For each split, the zero
mode of $F_t-M(t)$ is $g(Z)-qW$. The other modes are
$\widehat P_k(W^{s_k}+m_k Z^{s_k}-m_k)$.
Parseval's identity followed by Tonelli's theorem gives the equality
in~\eqref{eq:gap}. No absolute convergence of the input Fourier series
is needed.

For $k\ne0$, if $D_k=0$ then $(1-z)^{s_k}+m_k z^{s_k}$ is constant
on an open interval by continuity and~\eqref{eq:density}. Differentiation
forces $m_k=((1-z)/z)^{s_k-1}$ there, which is impossible.

For the upper bound take independent copies $Z_i$ and put
\[
 T_j=(1-Z_j)\prod_{i<j}Z_i,\qquad B_k=\sum_{j\ge1}T_j^{s_k}.
\]
The weights $T_j$ sum to one almost surely because the decreasing
residual product tends to zero in mean. Hence $|B_k|\le1$. Splitting
off the first term gives $B_k=W^{s_k}+Z^{s_k}B'_k$ with an independent
copy $B'_k$. Its mean is $m_k$. Conditional variance in the complex
plane yields
\[
 D_k=\E|B_k-m_k|^2\le 1-|m_k|^2 .
\]

It remains to bound the $D_k$ away from zero simultaneously. Uniformly
over $r\in[0,1/2]$ we have
\begin{equation}\label{eq:decay}
 m_k=O_h(|k|^{-1}),\qquad
 D_k=\frac{\E W^2}{1-\E Z^2}+O_h(|k|^{-2}).
\end{equation}
Indeed the integrals of $W^{s_k}$ and $Z^{s_k}$ are $O_h(|k|^{-1})$
by one integration by parts on each support interval. For the phase
$\ln y$ the reciprocal derivative is $y$, which makes the boundary
term vanish at zero. For $\E[W^{s_k}Z^{\overline{s_k}}]$ use the
phase $\ln((1-z)/z)$ with reciprocal derivative $-z(1-z)$.
The amplitudes after removing the exponentials are polynomials, so
the bounds are independent of the endpoints. Now
$|1-\E Z^{s_k}|\ge\E W$, and both $\E W$ and $\E W^2$ are continuous
and strictly positive on the compact parameter interval. Expanding the
centered square in $D_k$ proves~\eqref{eq:decay}. This gives the lower
bound at high frequencies. Continuity and strict positivity handle
the finitely many remaining modes, and Parseval finishes the proof.
\end{proof}

\section{Recovering the external mean}\label{sec:inverse}
Write $A(y)=y^2p(y)$. On the support of $W$, namely
$(0,r)\cup(1/2,1-r)$ up to endpoints, its density is $p$.
Two integrations by parts in $\int yp(y)e^{u_k\lg y}\,dy$ give
\begin{equation}\label{eq:endpoints}
 m_k=\frac{b}{u_k}
 \left[A(r)e^{u_k\lg r}+A(1-r)e^{u_k\lg(1-r)}-A(1/2)\right]
 +O_h(|k|^{-2}).
\end{equation}
The term at zero is omitted. For the second integration the amplitude
is $A'(y)$, and $yA'(y)$ vanishes at zero. Dividing by
$1-\E Z^{s_k}$ preserves this expansion by the preceding estimates.

\begin{theorem}\label{th:inverse}
At $\alpha=1/2$, for every fixed $h$, $|m_k|\asymp_h |k|^{-1}$ for
all $k\ne0$. Given $a,h$, the hybrid mean profile $M$ determines $P$.
For every real $\eta$,
\[
 \norm{M-\bar M}_{H^{\eta+1}(\mathbb T)}
 \asymp_h \norm{P-\bar P}_{H^\eta(\mathbb T)},
\]
where squared norms weight each squared Fourier coefficient by
$(1+k^2)$ raised to the indicated exponent.
\end{theorem}
\begin{proof}
At $r=1/3$ the two positive endpoint phases in~\eqref{eq:endpoints}
coincide. Their combined amplitude divided by $A(1/2)$ is
$(20/9)(8/9)^{h-1}$, unequal to one by prime factorization. The reverse
triangle inequality gives the lower bound for large $|k|$.

For the remaining frequencies write $p(y)=\sum_j p_j y^j$ and put
$R_y(v)=\sum_j p_j y^{j+2}/(j+2+v)$. Direct integration at $v=u_k/b$
gives
\[
 \E W^{s_k}=e^{u_k\lg(1/3)}
 [R_{1/3}(v)+R_{2/3}(v)]-R_{1/2}(v).
\]
A zero would force equality of the squared moduli of the bracket
and $R_{1/2}(v)$. On the imaginary axis each squared modulus is
a rational function over $\mathbb Q$ obtained by multiplying the
expression at $v$ by its value at $-v$. The difference is a nonzero
rational function, since $R_y(v)=A(y)/v+O(|v|^{-2})$ and the leading
amplitudes above are unequal. Its vanishing would make $v$ algebraic.
But $v$ is nonreal and $2^v=1$, contradicting the Gelfond--Schneider
theorem~\cite[Theorem~10.1]{Gelfond} for an algebraic irrational
exponent. Thus no mode is lost. The norm comparison and recovery of
$\bar P=\bar M-q$ follow from~\eqref{eq:mult}.
\end{proof}

\section{The external merge profiles}\label{sec:profiles}
We need slightly more than the existence of cusps in the mean.
In the original size variable the full second derivative of a suitable
mean approximation consists of positive point masses. We include the
calculation also used for growing samples in~\cite{Long}.

At a linear merge of lengths $l,j$ the saving from $l+j$ comparisons
is the last run of the uniform binary word of child labels. Its
expectation is $l/(j+1)+j/(l+1)$ by symmetry of the gaps. Over a fixed
tree the words are independent, since they specify a permutation
bijectively by recursive allocation of ranks. Both trees below have
child size ratio at most two. A final run of length at least $u$ thus
has probability at most $2(2/3)^u$. The external variance is $O(n)$
by summing bounded variances, so $V=0$. The mean formulas below give
$a=1$ in~\eqref{eq:external}.

\paragraph{Queue merging.}
Start with singleton lists, repeatedly removing the first two and
appending their merge~\cite{GS}. Write
\[
 A_0=\sum_{j\ge0}\frac1{2^j+1},\qquad b_0=A_0-1.
\]
As in Chen, Hwang and Chen~\cite[Theorem~1]{CHC}, the mean is
$x(n)=F(n)+O(\lg(n+1))$ with
\begin{equation}\label{eq:queue}
 F(u)=(\lfloor\lg u\rfloor+2-A_0)u-2^{\lfloor\lg u\rfloor+1}
 \quad(u>0).
\end{equation}
To see this, number the original lists $2n-1,\ldots,n$ in order.
Immediately before building node $i$ the queue consists of indices
$2i+1$ down to $i+1$, by induction. Thus the tree is complete with
last level filled from the left in increasing index order. The two
child leaf counts at any node differ by a factor of at most two,
since expanding one level can at most double either count. For
$p_0=\lfloor\lg n\rfloor$ the leaf depths sum to
$(p_0+2)n-2^{p_0+1}$ by counting the $2^{p_0+1}-n$ leaves at depth
$p_0$. Only one subtree per level can straddle the fill boundary.
Perfect subtrees with $2s=2^{j+1}\le n$ leaves number $n/(2s)+O(1)$
by counting aligned blocks of length $2s$ inside $[n,2n)$.
Their root merges save $2s/(s+1)$ in expectation. Summation gives
the claimed correction, since the omitted geometric tail costs $O(1)$.
The slope jumps of~\eqref{eq:queue} are one at each power of two.

\paragraph{Top-down merging.}
The mean oscillations and cusps at dyadic mantissas are classical
\cite[Theorem~4 and p.~690]{FG}. See also~\cite{Hwang98,HJT}.
The mean cost of a balanced root merge is
$g_0(m)=m-2+2/(\lceil m/2\rceil+1)$, including zero for $m=0,1$.
Let $\widetilde g_0$ be its linear interpolant. At level $j$ the
$2^j$ sizes are the neighboring integers around $n/2^j$, padding
with empty and singleton lists if necessary. This follows by halving
the preceding sizes. Thus the first sum below equals $x(n)$ at $u=n$:
\[
 F(u)=\sum_{j\ge0}2^j\widetilde g_0(u/2^j)
 +\sum_{\ell\ge1}2^{-\ell}(\widetilde g_0(2^\ell u)-2^\ell u).
\]
The second sum is bounded by two. On compact subintervals of
$(0,\infty)$ the first sum is locally finite and the $\ell$th correction
has slopes $O(2^{-2\ell})$ at $O(2^\ell)$ pieces. Thus the derivative
series converges locally in bounded variation, with a purely atomic
second derivative. The slope jumps of $\widetilde g_0$ at odd and even
positive integers $m$ are respectively $8/((m+1)(m+3))$ and
$-8/((m+2)(m+4))$. At $2^j l$ with $l$ odd and positive,
$j\in\Z$, the total jump is
\[
 \frac8{(l+1)(l+3)}-\sum_{i\ge1}
 \frac8{(2^i l+2)(2^i l+4)} .
\]
For $l\ge3$ the positive term is at least $3/l^2$ and the deductions
total at most $8/(3l^2)$. At $l=1$ the first term is one, the first
two deductions total $1/2$ and the remaining sum is at most $1/6$.

In both cases $F(2u)=2F(u)+2u$ by reindexing or direct evaluation.
The external profile is $P(t)=2^{-t}F(2^t)-t$. It is periodic and
Lipschitz. Almost everywhere $P'(t)=b(F'(2^t)-2^{-t}F(2^t))-1$.
Consequently, on $\mathbb T$,
\begin{equation}\label{eq:measure}
 P''=\nu+f(t)\,dt
\end{equation}
with $f$ integrable and $\nu$ a positive atomic measure.
Each jump of $F'$ gives an atom of $b$ times its size at the corresponding
logarithmic phase. The total mass of $\nu$ is $b$, since scaling
increases the slope by one per half-open octave. The periodic extension
counts the seam at zero once.

\section{Exact regularity of the hybrid mean}\label{sec:regular}
\begin{theorem}\label{th:regular}
For either merge rule, every fixed $h$ and all $\alpha\in[0,1]$,
the hybrid mean profile belongs to $C^{1,1}(\mathbb T)$ and does
not belong to $C^2(\mathbb T)$.
\end{theorem}
\begin{proof}
Take distributional derivatives on the circle and write $\delta_x$
for a unit point mass at $x$ modulo one. Define
\[
 \mu=b\left[A(r)\delta_{-\lg r}
       +A(1-r)\delta_{-\lg(1-r)}-A(1/2)\delta_0\right],
\]
omitting the first term when $r=0$. Equation~\eqref{eq:endpoints}
gives $u_k m_k=\widehat\mu_k+O_h(|k|^{-1})$ for $k\ne0$.
Since the Fourier coefficients of $P''$ are bounded by~\eqref{eq:measure},
those of $M'''-\mu*P''$ are square summable by~\eqref{eq:mult}.
The latter distribution therefore has an $L^2$ density. Convolution
of $\mu$ with the integrable part of $P''$ also gives a density.
Hence $M'''$ is a finite measure whose atomic part is $\mu*\nu$.

If $\mu$ has nonzero total mass then so does $\mu*\nu$, because
$\nu(\mathbb T)=b$. This covers $r=0$ and $r=1/2$, where $\mu/b$
equals respectively $(A(1)-A(1/2))\delta_0$ and $A(1/2)\delta_0$.
In the former case $A(1)=0$ for $h>1$ and $A(1)=2$ for $h=1$.

Now assume $0<r<1/2$ and $\mu(\mathbb T)=0$. Choose $k\ne0$ with
$\widehat\nu_k\ne0$, possible by uniqueness of Fourier coefficients
since $\nu$ is nonzero and purely atomic. If $\widehat\mu_k=0$,
equality in the triangle inequality forces both positive endpoint
phases to be one. Thus $r$ and $1-r$ are integer powers of
$2^{1/|k|}$. The first $|k|$ powers starting at exponent zero are
linearly independent over the rationals by Eisenstein's criterion
for $X^{|k|}-2$. Reduce both exponents modulo $|k|$. The rational
coefficients are positive, so their sum of powers can equal one only
when both residues are zero. This is impossible since $1-r$ lies
strictly between $1/2$ and one. Thus $\widehat\mu_k\widehat\nu_k\ne0$.

In all cases $M'''$ has an atom. A periodic distribution whose derivative
is a finite measure has a bounded-variation representative, obtained by
integrating the measure and adding a constant. In particular $M''$ is
represented by a bounded function with a jump. Integrating once gives
a Lipschitz first derivative and the jump precludes a continuous
second derivative.
\end{proof}

This contradicts the infinite differentiability assertion following
\cite[eq.~(16)]{ILN}. A short independent test is available in the
queue case at half buffer. As shown below, the external coefficients
have magnitude comparable to $|k|^{-2}$. By Theorem~\ref{th:inverse}
we obtain $|\widehat M_k|\asymp_h |k|^{-3}$. A continuous third
derivative would force $|k|^3|\widehat M_k|\to0$ by the
Riemann--Lebesgue lemma. Translating the external profile preserves
this obstruction.

\section{Comparison with the conference bounds}\label{sec:correct}
All equation numbers attributed to ILN refer to the published
AofA 2026 version~\cite{ILN}. From~\eqref{eq:queue} the correct profile is
\[
 P_q(t)=1-\{t\}-2^{1-\{t\}}-b_0,\qquad \{t\}=t-\lfloor t\rfloor .
\]
At powers of two both external trees are perfect and their comparison
counts have the same law. The mean correction per item tends to
$-A_0=-1.264499780348\ldots$. In contrast, every translate of
$1-\{t\}-2^{1-\{t\}}$ is at least $-1$ by concavity on one period.
Thus the phase shift in ILN (7) cannot supply the additive correction.
This test is independent of the ambiguous parentheses in ILN (8).
Integrating the linear and exponential terms separately gives
\[
 \widehat P_{q,0}=\tfrac12-1/b-b_0,\qquad
 \widehat P_{q,k}=\frac1{u_k}-\frac1{b+u_k}
 =\frac1{2\pi k(i-2\pi k/b)}\quad(k\ne0).
\]
Besides the phase factor in ILN (9), the denominator there multiplies
by $b$ where the integral gives division by $b$.

For either merge rule let $Z_i,T_i$ be as in the proof of
Theorem~\ref{th:gap}, and put
\begin{equation}\label{eq:series}
 Y_t=\sum_{j\ge1}\left(\prod_{i<j}Z_i\right)g(Z_j)
       +\sum_{j\ge1} T_j P(t+\lg T_j).
\end{equation}
The first series converges in $L^2$ by summing geometric norms,
and the second is bounded by $\|P\|_\infty$ since the weights sum
to one. Splitting at the first step and conditioning shows that its
mean and variance satisfy~\eqref{eq:moments} with $V=0$.
Both are continuous by uniform continuity of $P$, hence equal $M,L$.
At half buffer this is ILN (10) with the indicated input. If
$Y^{\rm print}$ uses (7) literally, coupling by the same splits yields
$Y^q_t=Y^{\rm print}_{t+b_0}-b_0$. This corrects the input to the
periodic law and preserves the contraction method of ILN. A horizontal
shift alone does not change the range of the variance.

For half buffer, $a=1$ and $h=1,2$, respectively, integration gives
\[
 q=\frac{36}{11}\left(1-\frac1{2b}\right),\qquad
 q=\frac{432}{169}\left(1-\frac7{12b}\right)
\]
as on p.~22:12 of ILN. The first sum of~\eqref{eq:series} has expectation
$q$. The extrema of $P_q$ therefore give
\[
 q-A_0\le M(t)\le q-b_0-\lg b-1/b .
\]
The following outward enclosures are disjoint from their counterparts
in ILN, Corollary~8, (21)--(22).
\begin{center}
\begin{tabular}{lll}
\toprule
Sample & Corrected queue mean coefficient & ILN enclosure\\
\midrule
One key & $[-0.35255,-0.26647]$ & $-0.0450\pm0.04303$\\
Three keys & $[-0.85953,-0.77345]$ & $-0.5520\pm0.04303$\\
\bottomrule
\end{tabular}
\end{center}
For verification, the tail of $A_0$ after 40 terms is below $2^{-39}$.
For $z=2$ and $z=b$, truncate $\ln z=2\sum_{j\ge0}v^{2j+1}/(2j+1)$,
$v=(z-1)/(z+1)$, after 16 terms. The error is at most
$2|v|^{33}/(33(1-v^2))$.

The top-down external endpoint $-1.2408$ used on p.~22:12 also needs
a rounding adjustment. At phase $\lg 85$ the coefficient exceeds
$-1.240756$. Indeed, for integer $j\ge1$ the top-down formula in
Section~\ref{sec:profiles} gives
\begin{equation}\label{eq:td}
 P_{\rm td}(\lg j)=\frac{x(j)-2}{j}-\lg j+
 \frac1j\sum_{k\ge0}\frac{1}{2^k(2^k j+1)} .
\end{equation}
Use the first four positive terms and the balanced recurrence for $x(85)$.
This tiny discrepancy does not invalidate the hybrid top-down means.
Appendix~\ref{sec:cert} verifies both of those bounds and all four
variance bounds in ILN, Corollaries~8--9, independently of ILN (9).

\appendix
\section{Certification of the surviving bounds}\label{sec:cert}
Take $\alpha=1/2$, $a=1$ and $h=1,2$. Write $P=c_0+Q$, using
\[
 (c_0,w)=(-1.252625,0.01190)\quad\text{or}\quad
 (-0.956964-b_0,0.04306)
\]
for top-down or queue merging, respectively. We use the bounds
\begin{equation}\label{eq:gridbounds}
 \norm Q_\infty\le w,\qquad \int_0^1 Q(t)^2\,dt\le w^2/2 .
\end{equation}
A finite verification is given below.

\paragraph{Averaging the residual.}
Couple~\eqref{eq:series} to the series with constant input $c_0$.
By Jensen's inequality the expected square of their difference is
at most $\E\sum_j T_j Q(t+\lg T_j)^2$. Conditional on the preceding
fractions, the current factor $W_j$ weights the integral of $Q^2$ by
$y f_W(y)\,dy$. Summing the expected preceding products gives $1/\E W$.
Thus an upper bound is the supremum over translations of the average
of $Q^2$ under the probability measure $y f_W(y)\,dy/\E W$, mapped
to $\lg y$ modulo one. The octave $[1/6,1/3]$ alone gives density
at least $by^2p(y)/\E W>0.08$ almost everywhere on the circle.
Indeed $\E W$ equals $11/36$ or $169/432$ and $p(y)$ is at least
$2$ or $5/3$ there. The measure contains $0.08$ times uniform measure.
The bound in~\eqref{eq:gridbounds} therefore gives $0.96w^2$.
By the triangle inequality both mean and standard deviation change by
at most $w\sqrt{0.96}$, using the contraction of orthogonal projection
off the constants for the latter.

\paragraph{Constant input.}
The mean is $q+c_0$ and the variance is
$L_*=\E(1+B/b-qW)^2/(1-\E Z^2)$ with $B=Z\ln Z+W\ln W$.
In order $h=1,2$ the needed log moments are
\begin{align*}
 \E B&=(-1/2,-7/12),\\
 \E B^2&=(5/6-\pi^2/18,\ 73/72-\pi^2/15),\\
 \E[WB]&=\left(-\frac{47}{216}-\frac{43b}{324}+\frac{\ln 3}{9},\
 -\frac{461}{1728}-\frac{823b}{6480}+\frac{13\ln 3}{135}\right).
\end{align*}
For the symmetric first two moments unfold to a beta variable and
differentiate the beta integral once or twice. For the last, integrate
$y p(y)[y\ln y+(1-y)\ln(1-y)]$ on $(0,1/3)\cup(1/2,2/3)$,
using substitution $z=1-y$ in the second term and the primitive
$z^{j+1}(\ln z-1/(j+1))/(j+1)$ for $z^j\ln z$.
Ordinary polynomial integration gives the remaining moments.
This gives $L_*=0.428111277,0.106794039$, respectively, to nine
decimal places. Applying the radius above to $\sqrt{L_*}$ and squaring
gives the following outward bounds for $L(t)$, contained in ILN (23)--(26).
\begin{center}
\begin{tabular}{lll}
\toprule
External method & One key & Median of three\\
\midrule
Top-down & $[0.41298,0.44351]$ & $[0.09930,0.11456]$\\
Queue & $[0.37468,0.48511]$ & $[0.08099,0.13615]$\\
\bottomrule
\end{tabular}
\end{center}
For top-down merging the same radius around $q+c_0$ is contained
in $-0.3407\pm0.01185$ and $-0.8477\pm0.01185$, respectively.
These roundings can be checked with the log series above at $2,3/2$,
and 20 terms of the alternating arctangent series in
$\pi=16\arctan(1/5)-4\arctan(1/239)$, bounding by the next terms.

\paragraph{Finite verification of~\eqref{eq:gridbounds}.}
Here are the loop bounds, sufficient precision and intermediate
inequalities to reproduce the calculation. Let $N=2^{17}$. On $[1,2]$
convexity and the secants on $[1/2,1]$ and $[2,4]$ give
$1-A_0\le F'\le3-A_0$ almost everywhere for both profiles, since
$F(1)=-A_0$ by the perfect trees and scaling. Also $F(u)/u$ increases
from $-A_0$ to $1-A_0$ by convexity with $F(0)=0$.
Thus $|(F(u)/u-\lg u)'|<1.6$ almost everywhere. The omitted
sum including its prefactor in~\eqref{eq:td} is below $2/j^2$.
For $N\le j<2N$ form upper bounds
\[
 U_j=|\widetilde P_j-c_0|+2/N ,
\]
where $\widetilde P_j=(x(j)-2)/j-\lg j$ for top-down and
$\widetilde P_j=P_q(\lg j)$ for queue merging. These cover the
entire cell $[j/N,(j+1)/N]$ in $u=2^t$, including the omitted sum.
The phase length of the cell is at most $1/(bj)$.

For clarity, the following pseudocode uses outward interval evaluation.
For each method initialize $D=I=0$, taking the upper endpoint of
each absolute value and each term added to $I$.
\begin{quote}\small
Set $x(0)=x(1)=0$. For $j=2,\ldots,2N-1$ set
$x(j)=x(\lfloor j/2\rfloor)+x(\lceil j/2\rceil)+g_0(j)$.\\
For $j=N,\ldots,2N-1$ evaluate $U_j$ as above using
$\lg j=17+\ln(j/N)/b$ and $2^{1-\{\lg j\}}=2N/j$.\\
Update $D\gets\max(D,U_j)$ and $I\gets I+U_j^2/(bj)$.
\end{quote}
The respective upper bounds for $(D,I)$ are
$(0.011891,0.000060)$ and $(0.043052,0.000865)$, proving
\eqref{eq:gridbounds}. For example use integer arithmetic in units of
$10^{-16}$, flooring each merge toll and adding $j$ units to enclose
the accumulated error for $x(j)$. For log arguments in $[1,2]$ floor
the first power $v$ in these units, multiply by the exact rational
$v^2$ and floor at each new power. Each power loses less than $9/8$
units since $v^2\le1/9$. Flooring each doubled term after division
and allowing 60 units in total covers all 16 terms and the series tail.
In the queue residual $b_0$ cancels exactly.

\paragraph{AI assistance.}
OpenAI Codex generated the mathematical arguments, manuscript text
and computational checks, assisted with literature searches and carried
out internal AI reviews. The contributor reports no human verification
of the mathematical contributions.

\end{document}